\documentclass[10pt,a4paper,leqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Var}{Var}

\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\prf}[1]{\phantomsection\label{pr:#1}}
\newcommand{\linkpf}[1]{\hyperref[#1]{\ref*{#1}}\enspace\hyperref[pr:#1]{p.~\pageref*{pr:#1}}}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\title[Products of spins]{Sharp H\"older inequalities and marginal diffusion rates for spins on a graph}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp Hölder inequalities and marginal diffusion rates for spins on a graph}}
\begin{document}
\begin{abstract}
For a finite ferromagnet with even single-site potentials whose second derivatives are nondecreasing on the positive half-line and whose limiting curvatures strictly dominate the interaction matrix in quadratic form, the covariance operator on the sum of the one-site spaces determines all H\"older exponents. The same exponents work with arbitrary log-concave changes of the site densities and arbitrary signed interactions dominated in modulus by the original couplings. The spins may have double wells. We prove a comparison for the logarithm of a product integral under two fields. Its linear bound uses the unperturbed magnetizations of functions of individual spins. This also gives the sharp entropy coefficient of a disclosed random walk of conditional observations. At every site the sharp uniform modified logarithmic Sobolev rate in all matrix sizes is twice the spectral gap of the reference marginal.
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{1pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt}
\setlength{\textfloatsep}{11pt plus 2pt minus 2pt}
\setlength{\intextsep}{10pt plus 2pt minus 2pt}
\tableofcontents
\medskip
\noindent\begingroup\small\setlength{\tabcolsep}{4pt}%
\begin{tabularx}{\linewidth}{@{}p{.27\linewidth}Xl@{}}\toprule
Hypotheses & Conclusion & Result, proof\\\midrule
Any finite graph & A second variation at zero field determines the uniform product and marginal entropy inequalities. & \linkpf{prod}\\
Signed interactions & The positive comparison graph controls field increments of logarithmic integrals. & \linkpf{field}\\
Successive observations & The norm of one averaged return gives the sharp scalar contraction. & \linkpf{walk}\\
One-site diffusion & Twice the reference marginal gap is sharp in every matrix size. & \linkpf{diff}\\
Cancellation in a cycle & The covariance of the signed model alone can fail. & \linkpf{sign}\\
\bottomrule
\end{tabularx}\endgroup
\par\medskip

\section{The product inequality}
Let $J$ be a symmetric matrix with nonnegative entries and zero diagonal on a finite set of sites. Give site $i$ an even $C^2$ potential $V_i$ with $V_i''$ nondecreasing on $[0,\infty)$. Suppose
\begin{equation}\label{tail}
 \operatorname{diag}(a_i)-J\succ0,\qquad a_i<\lim_{x\to\infty}V_i''(x).
\end{equation}
This allows $V_i(x)=x^4/12-b_i x^2/2$ for every real $b_i$, at any coupling strength. Consider all laws
\begin{equation}\label{law}
 \mu_g(\dd x)\propto
 e^{x^\top Bx/2+g^\top x-\sum_i V_i(x_i)}\prod_i l_i(x_i)\dd x_i,
 \qquad B=B^\top,\quad |B_{ij}|\le J_{ij}.
\end{equation}
Here $g$ is real and $l_i$ is log-concave and positive on an open interval. It may vanish outside that interval. An affine upper bound on each $\log l_i$ and \eqref{tail} give a Gaussian envelope up to a linear exponential. Write $\mu_g^0$ for the choice $B=J$, $l_i=1$. The reference law is $\mu_0^0$.

Fix any nonempty subset $S$ of sites. Write $K_{ij}^0f=\E_0^0[f(X_j)\mid X_i]$. On the direct sum of the centred marginal $L^2$ spaces of the reference law, let $C=(K_{ij}^0)_{i,j\in S}$. Thus
\[
 \langle u,Cu\rangle=\E_0^0\bigg(\sum_{i\in S}u_i(X_i)\bigg)^2 .
\]
In particular $C_{ii}=I$. All other sites are integrated out.
\begin{theorem}\label{prod}
For $1\le p_i<\infty$ the following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $\operatorname{diag}(p_i I)\succeq C$.
\item For every $\mu=\mu_g$ in \eqref{law} and measurable $f_i\ge0$,
$\E_\mu\prod_{i\in S}f_i(X_i)\le\prod_{i\in S}\|f_i\|_{L^{p_i}(\mu_i)}$.
\item For all such $\mu$ and probability laws $\nu\ll\mu$,
$\sum_{i\in S}D(\nu_i\Vert\mu_i)/p_i\le D(\nu\Vert\mu)$.
\end{enumerate}
The least common exponent is $\|C\|$.
\end{theorem}

For Gaussian vectors the covariance test reduces to linear functions \cite{cdp}. For a general spin the conditional mean of a linear function can be nonlinear even on one edge. The operator in the theorem keeps this dependence. On trees one can move bounds on logarithms from the leaves to the root \cite{tree}. On a cycle, integrating one spin produces a function of several remaining variables.

We use the field comparison of Ding, Song and Sun \cite{dss} and its continuous-spin developments \cite{abbd,ho} as a guide. In particular Ho's induction on sites and on the support of a field increment gives the boundary argument for linear magnetization. The additional quantity here is a logarithm of a conditional product integral. It evolves by a nonlinear equation. The square of its gradient cancels when two derivatives agree, even for two different backgrounds. This cancellation leaves a linear operator on the comparison side.

\section{Two fields}
Say that $w$ bounds $u$ if $w$ is odd, nondecreasing, bounded and Lipschitz, and
\begin{equation}\label{mod}
 |u(y)-u(x)|\le 2w((y-x)/2),\qquad y\ge x.
\end{equation}
Every bounded Lipschitz $u$ admits such a bound by truncating a linear function. Put $U=\sum_i u_i(X_i)$ and $W=\sum_i w_i(X_i)$.
\begin{theorem}\label{field}
If $w_i$ bounds $u_i$ at each site and $|h_i|\le d_i$, then
\begin{equation}\label{tw}
 \left|\log\E_{g+h}e^U-\log\E_{g-h}e^U\right|\le 2\E_d^0 W.
\end{equation}
The same holds for the difference of the two expectations of $U$. In particular
$|\E_{g+h}X_j-\E_{g-h}X_j|\le 2\E_d^0 X_j$.
\end{theorem}
For the last assertion use clipped identities for $u_j,w_j$. Scaling and differentiation at zero give the linear assertion. Under the reference interactions each increasing function has increasing expectation in every field coordinate, by positive association. For completeness, condition on the last coordinate. Induction gives nonnegative conditional covariances and shows that both conditional expectations increase in that coordinate by differentiating in the fields. The one-dimensional covariance inequality finishes the induction. At zero field the odd sums have mean zero.

\subsection{A comparison on the half-plane}
Let $P_t$ be convolution with the centred Gaussian of variance $t$. Let $H_+,H_-,H_0$ be smooth positive functions with log slopes $-a x+O(1)$, possibly different $a>0$, and bounded second log derivatives. Write
\[
 q_\alpha=(\log P_t H_\alpha)',\quad
 L_\pm=\log\frac{P_t(H_\pm e^{u_\pm})}{P_tH_\pm},\quad
 R=\frac{P_t(H_0 w)}{P_tH_0}.
\]
Take bounded Lipschitz data and $w$ nondecreasing. No symmetry is required of $H_0$ or $w$.
\begin{lemma}\label{heat}
With $z=(y-x)/2$, the two bounds
\begin{align}
 q_+(y)-q_-(x)&\le2q_0(z),\label{q}\\
 |L_+(y)-L_-(x)|&\le2R(z)\label{r}
\end{align}
on $y\ge x,\ 0\le t\le T$ follow from the same bounds at $t=0$ and on $x=y$.
\end{lemma}
\begin{proof}\prf{heat}
All slopes have linear growth and bounded space derivatives uniformly up to $T$. Indeed, at argument $y$ the point being averaged has Gaussian centre $y/(1+at)$ and variance parameter $v=t/(1+at)$ with a multiplier whose logarithm is Lipschitz. Dividing the multiplier by its value at the centre gives upper and lower bounds $e^{\pm C|x-y/(1+at)|}$. The second moment about the centre is at most $C_T v$. The slope derivative is the average initial derivative plus the variance of the initial slope. Also $0\le R'\le C_T\operatorname{Lip}(w)$ by the covariance formula with factor $1/t$.

The equations, with subscripts denoting time derivatives here, are
\[
 q_t=q''/2+qq',\qquad L_t=L''/2+qL'+(L')^2/2,\qquad
 R_t=R''/2+q_0R'.
\]
For \eqref{q} add $e(1+x^2+y^2)$ to the right, $e=\delta e^{At}$. At first contact the two spatial derivatives are $q_0'(z)+2ey$ and $q_0'(z)-2ex$. The second derivative along $(-1,1)$ bounds the difference of second derivatives by $2q_0''(z)+4e$. Substitution bounds the excess time derivative over $2(q_0)_t$ by $C e(1+x^2+y^2)$, using the common derivative times the slope difference and linear growth for the errors. Large $A$ precludes contact. The penalty confines contacts to a compact set and the boundary inequalities keep them interior. Let $\delta$ decrease to zero.

For either signed difference in \eqref{r} use the same argument with $R'$ as common derivative. The drift is bounded by \eqref{q} since $R'\ge0$. The difference of the two squares, with either sign, contributes at most $2e\|R'\|_\infty(|x|+|y|)+2e^2(x^2+y^2)$. Take $\delta$ small enough that $e\le1$ and pass to the limit.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.94cm,y=.8cm]
\fill[PaleBlue] (0,0)--(4.2,4.2)--(0,4.2)--cycle;
\draw[->] (0,0)--(4.8,0) node[right] {$x$};
\draw[->] (0,0)--(0,4.7) node[above] {$y$};
\draw[Teal,very thick] (0,0)--(4.2,4.2) node[right] {$y=x$};
\draw[Rust,thick,->] (2,2)--(1,3);
\fill[Rust] (1,3) circle (2pt);
\node[above,Rust] at (1,3.1) {$z>0$};
\node[block] (a) at (10,3.9) {Initial values at $t=0$\\delete spin $i$};
\node[block,draw=Teal,fill=PaleTeal] (b) at (10,1.45) {Boundary values at $z=0$\\keep spin $i$, set $h_i=0$};
\draw[map] (a.west)--(4.55,3.9);
\draw[->,Teal,thick] (b.west)--(2.2,2.2);
\end{tikzpicture}
\caption{Two reductions for the heat equation. On the diagonal the conditioning adds a quadratic potential to the retained spin. The comparison law receives the same potential.}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{field}]\prf{field}
First take smooth potentials quadratic up to affine terms on each tail and smooth penalties $-\log l_i$ with bounded first and second derivatives. Induct first on the number of spins and then on the number of nonzero entries of $h$. We can reduce $d$ to $|h|$ by monotonicity. The zero increment is immediate. Choose $i$ with $h_i\ne0$, interchanging the two fields if necessary to make $h_i>0$. Use a hat to omit $i$, and write $\beta=B_{\hat i,i}$ and $j=J_{\hat i,i}$. Write $Z,Z^0$ for the partition functions on the remaining graph. For a sufficiently large $T$ set
\begin{align*}
 H_\pm(x)&=e^{-V_i(x)+x^2/(2T)} l_i(x)
       Z(\widehat g\pm\widehat h+\beta x),\\
 H_0(x)&=e^{-V_i(x)+x^2/(2T)} Z^0(\widehat d+jx),\\
 u_\pm(x)&=u_i(x)+\log\E_{\widehat g\pm\widehat h+\beta x}e^{\widehat U},
 & w(x)&=w_i(x)+\E^0_{\widehat d+jx}\widehat W .
\end{align*}
The expectations on these lines are on the smaller graph. Here $w$ is nondecreasing. Each full exponent before integration has a negative definite quadratic part plus a function with bounded gradient, by \eqref{tail}, also after adding $x^2/(2T)$. Completing the square in the other coordinates gives a negative quadratic with positive Schur complement coefficient and a log multiplier with bounded derivative. Conditional second moments about the moving Gaussian centre are uniformly bounded by the same division at the centre as in Lemma~\ref{heat}. Thus log slopes have bounded derivatives by differentiation of $Z$, and the conditional functions in the last line are Lipschitz by the covariance formula.

For $y\ge x$, the two smaller fields have half-difference $\widehat h+\beta z$, dominated by $\widehat d+jz$. The induction hypothesis gives \eqref{r} initially. It also bounds the increment of the log partition slopes by $2j^\top\E^0_{\widehat d+jz}X_{\hat i}$, using the linear assertion component by component. The integral of $V_i''$ over $[x,y]$ is smallest at the centred interval of that length. Concavity of $\log l_i$ and the common quadratic correction now give \eqref{q} initially.

At $x=y$ and $t>0$, completing the square in the heat convolution restores the full graph with the same added site potential in all three laws,
\[
                 \frac12(t^{-1}-T^{-1})X_i^2.
\]
At site $i$ the two fields are both $x/t$, and the reference field is zero. Other fields are unchanged. The heat slopes equal the corresponding mean spins divided by $t$, less the evaluation argument divided by $t$. Thus \eqref{q} and \eqref{r} follow on the diagonal by the second induction, since the increment there has lost coordinate $i$. The same added potential is admissible for every $0<t\le T$.

Use \eqref{r} at time $T$ and arguments $T(g_i+h_i),T(g_i-h_i)$. The quadratic correction disappears and the reference argument is $Th_i$. This proves \eqref{tw} and completes both inductions.

For the general case truncate $V_i''$ at levels increasing to its limiting curvature, above $a_i$ and strictly below the limit when approached from below. Smooth with even unimodal compactly supported mollifiers. Monotonicity in $|x|$ persists by integrating centred interval indicators. Integrate twice with the original value and zero derivative at zero. Constant curvature needs no change. Approximate each convex penalty, allowing infinite values, by finite maxima of affine minorants increasing to it off possible endpoints, including a fixed affine lower bound. Smooth with uniform errors tending to zero. The approximants admit a common integrable bound of the form in \eqref{tail} times a linear exponential, also with polynomial factors. Dominated convergence proves the result.
\end{proof}

\section{Products and observations}
For $i\in S$ put $A_i(x)=\E_\mu[\prod_{j\ne i}f_j(X_j)\mid X_i=x]$, with unused factors one. If $w_j$ bounds $\log f_j$, Theorem~\ref{field} on the graph with $i$ removed gives
\begin{equation}\label{cond}
              \log A_i\quad\text{bounded as in \eqref{mod} by}\quad
                    \sum_{j\ne i}K_{ij}^0w_j .
\end{equation}
Indeed the conditioning changes fields by the column $B_{\hat i,i}$ times the conditioned value. The reference functions are odd by reflection and nondecreasing by association. They are Lipschitz since the field variance of each spin is bounded by its zero-field variance by Theorem~\ref{field} applied to linear functions and differentiation. Use conditional integrals for all arguments, even outside a site's support.

\begin{proof}[Proof of Theorem~\ref{prod}]\prf{prod}
Increase the exponents by $\epsilon>0$, retaining the notation $p_i$, and first cut the perturbed sites to compact intervals. Start with bounded Lipschitz logarithms. Replacing $f_i$ by $A_i^{1/(p_i-1)}$ maximizes the product ratio at that site by H\"older's inequality. Change its bound to $(p_i-1)^{-1}\sum_{j\ne i}K_{ij}^0w_j$. This minimizes $\langle w,Dw\rangle$ in that coordinate, with $D=\operatorname{diag}(p_i I)-C\succeq\epsilon I$. All bounds are centred. The decrease is $p_i-1$ times the squared change. In repeated full sweeps the changes tend to zero. Each coordinate of $Dw$ vanishes just after its update, hence $\|Dw\|\to0$ at sweep ends and $\|w\|\to0$.

For $a>0$, $w_i(a)^2\mu_i^0([a,\infty))\le\|w_i\|^2$ with the uncut zero-field reference marginal. The logarithms therefore have vanishing oscillation on the compact supports. After separate scaling the improved ratios tend to one. Remove slack and cutoffs by bounded convergence. Bounded approximation in the marginal laws and truncation give (ii). The variational formula for relative entropy with $f_i=e^{g_i/p_i}$ gives (iii) by separate suprema over bounded $g_i$. Testing (iii) on density proportional to $\prod_i f_i$ and using the same variational formula gives the converse for bounded logarithms, hence in general. Twice differentiating (ii) at $f_i=e^{t u_i}$ at zero for the reference law gives (i) by density.
\end{proof}

A walk takes successive fresh draws from the pair conditionals, using only the most recent spin, starting at a fixed site $o$. Let $D_a$ denote conditional expectation of an input function given the final spin on walk $a$. Thus $D_a$ is the product of the corresponding $K_{ij}$. Choose a walk independently with probabilities $\alpha_a$ and disclose it with the final spin. Put $H(f)=\E f\log f-(\E f)\log\E f$.
\begin{theorem}\label{walk}
For countably many finite walks the least uniform coefficient in
$\sum_a\alpha_a H(D_a f)\le cH(f)$ for nonnegative functions is
\[
               c=\left\|\sum_a\alpha_a (D_a^0)^*D_a^0\right\|
\]
on the centred reference space at $o$. This is also the complete coefficient if each walk has, under all allowed changes, a joint input and output law with nonnegative ordered minors through order three, allowing reflection of each output. For this last assertion it suffices that all finite interval coarsenings have these minors. More generally the upper bound for a given perturbed law requires the minor condition only for that law, since the scalar bound is uniform.
\end{theorem}
\begin{proof}\prf{walk}
Take finitely many terms and compact cuts. For a density with bounded Lipschitz logarithm replace $f$ by the normalization of
\[
          \exp\bigg(\frac1{c'}\sum_a\alpha_a D_a^*\log D_af\bigg),
          \qquad c'>c .
\]
This maximizes the tangent lower bound obtained by linearizing the output terms in $\sum_a\alpha_a H(D_a f)-c'H(f)$. By \eqref{cond} and its linear version the bound on the logarithm is acted on by the reference return divided by $c'$. Its norm tends to zero. The compact argument above gives the inequality. For bounded input, removing cuts gives convergence of all bounded entropy integrals: joint pair laws converge in total variation, so the mean total variation error of each conditional kernel against its limiting starting law tends to zero by inserting the approximating kernel with that starting law. Telescope along the walk. Approximate and truncate inputs by lower semicontinuity at output and entropy convergence at input. Let $c'\downarrow c$ and take partial sums. The reverse bound follows at the reference law by bounded perturbations of one.

For the complete assertion replace $H$ by $H(F)=\E\Tr F\log F-\Tr(\E F)\log(\E F)$ for positive semidefinite matrix tests of finite mean and entropy in any finite size. On finite interval partitions the scalar tests of Lemma~\ref{quant} preserve input entropy on averaging and dominate all output entropies simultaneously. The scalar inequality on coarsenings follows by lifting and conditional Jensen. Refinement gives the claim by $L^1$ convergence of conditional means and lower semicontinuity, including singular inputs.
\end{proof}

\subsection{Common scalar tests}
We give the common test argument of \cite{tree} to keep track of the simultaneous comparison when several walks share an input. We call a finite joint array ordered here when its minors of orders one through three on increasing indices are nonnegative.

\begin{lemma}\label{quant}
For finite input probabilities $p_i>0$ in order and positive semidefinite tests $F_i$ there exist nonnegative scalar tests $f_z$, $0<z<1$, with
\[
 H(F)=\int_0^1 H(f_z)\dd z,\qquad
 H(\E[F\mid Y])\le\int_0^1 H(\E[f_z\mid Y])\dd z
\]
simultaneously for all ordered joint arrays with these input masses.
\end{lemma}
\begin{proof}\prf{quant}
Set $C_i=\sum_{k\le i}p_k F_k$, $C_0=0$, $a_i=p_i/\sum_{k\le i}p_k$. The entropy is the sum over $i>1$ of
\[
 \int_{a_i}^1\Tr[(1-u)C_i-C_{i-1}]_+\frac{\dd u}{u(1-u)}
 +\int_0^{a_i}\Tr[(1-u)C_i-C_{i-1}]_-\frac{\dd u}{u(1-u)}.
\]
Here the negative part is a magnitude. Apply the integral formula for relative entropy \cite[Theorem 6]{fr} to the two masses $C_i-C_{i-1},C_{i-1}$ against $a_i C_i,(1-a_i)C_i$. In the two pencils $A-vB$ use $u=a_i v$ and $u=1-(1-a_i)v$. The weights add and the unused parts vanish by positivity. The logarithmic terms telescope. Work on the range of $C_i$, or take positive approximations.

Start at $c_n(z)=\Tr C_n$. The convex function $\Tr(C_i-t C_{i+1})_+$ is zero above one and affine below zero. Its distributional second derivative has mass $m=\Tr C_{i+1}$, first moment $\Tr C_i$ and support in $[0,1]$. For $m>0$ multiply $c_{i+1}(z)$ by the decreasing quantile of this measure divided by $m$, evaluated at $m^{-1}\int_0^z c_{i+1}$. Otherwise use zero. This gives $0\le c_i\le c_{i+1}$ and
\[
 \int(c_i-t c_{i+1})_+\dd z=\Tr(C_i-t C_{i+1})_+.
\]
Indeed the quantile argument is uniform under $c_{i+1}\dd z/m$, and integrating the second derivative twice from the right gives the formula. Traces and negative parts agree too. Put $p_i f_z(i)=c_i-c_{i-1}$, $c_0=0$.

For $0\le E\le I$ the first cuts $t_i$ with $\int_{t_i}^1 c_i=\Tr EC_i$ are increasing. The upper tail from $t_{i+1}$ contains the lowest ratios $c_i/c_{i+1}$, so its $c_i$-mass is
\[
 \sup_{0\le u\le1}\{u\Tr EC_{i+1}-\Tr(u C_{i+1}-C_i)_+\}\le\Tr EC_i .
\]
At ties take either one-sided quantile value, and zero denominators have no mass. Hence for coefficients with all negative terms before the positive ones a cut between the groups gives
$\Tr(\sum_i v_i C_i)_+\le\int(\sum_i v_i c_i)_+\dd z$
by maximizing over $E$.

Let $K$ be the forward stochastic matrix and put $D_{ij}=K_{i,\le j}-K_{i+1,\le j}$ with a final auxiliary zero row. The output cumulative masses are $\sum_iD_{ij} C_i$. The entries of $D$ are nonnegative by two-column grouping. Consecutive-row two-minors at cuts $j<k$ before the last column are the three-row determinants of $K$ on the column groups through $j$, between the cuts and beyond $k$, by row subtraction. The last row pair uses a two-minor on the first two groups, and the last column is supported at the last row. For positive entries before the last column all other two-minors follow by ratios. For the general case smooth on both sides by row-normalized matrices proportional to $e^{-(i-j)^2/\delta}$. These have strictly positive minors by the exponential determinant (Rolle's theorem and coalescence to the Vandermonde determinant). Cauchy--Binet gives strict two-minors when the rank is at least two, and rank one is immediate. Take the limit. Thus $(1-u)D_{ij}-D_{i,j-1}$ has the required signs. Apply the cut bound to both parts of every output integral. For the negative part use the positive-part bound and subtract the trace. This proves the output comparison, since all adjacent input pencils have the same integrated positive and negative parts as their matrix counterparts.
\end{proof}

\section{The diffusion constant at a vertex}
Let $\lambda_i$ denote the spectral gap of the reference marginal, in the convention
$\lambda_i\Var_{\mu_i^0}g\le\int |g'|^2\dd\mu_i^0$. Take the best constant on smooth functions constant off a compact set. For $B\succ0$ write $\mathrm D\log_B$ for the differential of the matrix logarithm.

\begin{theorem}\label{diff}
Over the entire class \eqref{law}, the best uniform modified logarithmic Sobolev rate at site $i$, in each matrix size, is given by
\[
 2\lambda_i H_{\mu_i}(F)\le
 \int \Tr F'\,\mathrm D\log_F(F')\dd\mu_i .
\]
This holds on smooth positive definite tests constant off a compact set and on their closure in entropy and energy. Scalar perturbations of the identity suffice for sharpness.
\end{theorem}
\begin{proof}\prf{diff}
Attach a leaf by the factor $\exp(-(x_i-y)^2/(2t))$, incorporating the diagonal terms into the potentials. The tail condition persists by a Schur complement with an arbitrarily small reduction of the new diagonal bounds. The initial joint law is unchanged. For its bare marginal $X$ and $Y=X+\sqrt t G$ with standard normal $G$, put $g(x)=\E[h(Y)\mid X=x]$. Differentiating the Gaussian density and using Cauchy--Schwarz gives
\[
 t\lambda_i\Var g(X)\le t\E |g'(X)|^2
 \le\E\Var(h(Y)\mid X).
\]
Smooth cutoffs justify Poincar\'e for bounded $h$, then use density. Thus the squared centred norm in either direction is at most $(1+t\lambda_i)^{-1}$.

For the matrix comparison use the one-step walk from $X$ to $Y$ in this enlarged graph. Only the original sites and edges vary. The joint density has the form $a(x)b(y)e^{xy/t}$, so every ordered minor is nonnegative by the exponential determinant used in Lemma~\ref{quant}. Integration over interval cells preserves the minors by multilinearity and ordering of the cells. Thus the last assertion of Theorem~\ref{walk} applies to this subclass irrespective of the signs on the original graph. The forward entropy loss is at least $t\lambda_i H(F)/(1+t\lambda_i)$ by Theorem~\ref{walk}. It is at most the expected matrix divergence from $F(X)$ to $F(Y)$, since conditioning on $Y$ minimizes this expected divergence. Here use the trace of $A(\log A-\log B)-A+B$, and subtract the value at the conditional mean to see the minimization. The expectation divided by $t$ tends to half the displayed energy. Use the integral Taylor remainder for $\Tr A\log A$ on a fixed positive spectral interval, dominated after division by $t$ by $C G^2$. Let $t$ decrease to zero. At the bare marginal $F=(1+\delta g)I$ gives the reverse bound on the rate as $\delta\to0$ by the definition of $\lambda_i$.
\end{proof}

\begin{example}\label{sign}
The signed zero-field covariance test can fail even with Gaussian spins.
\end{example}
\begin{proof}\prf{sign}
Take three spins with unit site curvatures, $B_{13}=t$, $B_{23}=-t$, $B_{12}=t^2$ and $0<t<1/3$. Take $J=|B|$. Integrating spin three gives zero coupling between one and two. The choice $p_1=p_2=1$ passes their signed test. Increasing the third curvature to two gives coupling $t^2/2$, which precludes independence and hence those exponents.
\end{proof}

The ordered-minor hypothesis in Theorem~\ref{walk} concerns a common input at one site. The marginal entropy question permits a single matrix function of the entire configuration.
\newpage
\begin{question}
For the family \eqref{law}, does the same covariance test characterize the marginal trace entropy inequality in every matrix dimension?
\end{question}

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}